\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Primes in arbitrary residue classes to moduli with prescribed divisors},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\F}{\mathbb F}

\newcommand{\PP}{\mathcal P}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\st}{\mathop{\sum}\nolimits^{*}}

\begin{document}
\begin{center}
{\LARGE\bfseries Primes in arbitrary residue classes to moduli\\[3pt]
with prescribed divisors\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
We choose a reduced residue class independently for each modulus.
For every $A>0$ we obtain a Bombieri--Vinogradov estimate
with error $O_A(X(\log X)^{-A})$ up to $Y=X^{0.5000085}$
on a family of moduli containing more than $10\%$ of the
integers in $(Y/2,Y]$ for all sufficiently large $X$.
Both the maximum over residue classes and the maximum over
endpoints are inside the sum of absolute discrepancies.
The restrictions concern only the sizes of divisors.
For example one may take all products $udv$ in this interval
with $X^{0.003}\le v\le X^{0.004}$
and $X^{0.0972}\le d\le X^{0.0974}$.
With a narrower choice of divisors, the level rises to $0.500072$.

The main estimate concerns balanced products $mn$ in classes
modulo $qt$, where $q$ is fixed and $t$ runs over squarefree
integers. Even the class modulo $q$ may change with $t$.
We control the contribution of the primitive characters
modulo $t$ by a matrix trace. Two frequencies in the resulting
cycle can be left free while the others are counted by a
determinant argument. The two free frequencies supply the
multipliers in a maximal moment of products of Kloosterman sums.
For this moment we use a stratification theorem of Kowalski,
Michel and Sawin. Away from the balanced range we use three
estimates of Maynard. The family of moduli excludes primes.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.28em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{Choosing the residue class}\label{sec:start}

For each modulus $l$ choose a reduced residue class $a_l$.
If two moduli have a common divisor, do their chosen classes
have to agree on it? In the Bombieri--Vinogradov theorem
they can be chosen independently \cite{Bomb,IK,Vino}.
We will keep this freedom as we go a little beyond the
square root, for moduli satisfying two conditions on divisor sizes.

Write
\[
  \Delta(f;y;l,a)=\sum_{n\le y} f(n)
       \left(\ind_{n\equiv a\bmod l}
                   -\frac{\ind_{(n,l)=1}}{\varphi(l)}\right),
 \qquad
  E(f;X,l)=\max_{(a,l)=1}\max_{y\le X}\abs{\Delta(f;y;l,a)}.
\]
We take $X\ge 2$ and $0\le y\le X$. Let $\Lambda$ denote the
von Mangoldt function and $\ind_{\PP}$ the indicator of the primes.
The Elliott--Halberstam conjecture \cite{EH} predicts the bound
$\sum_{l\le X^\theta}E(f;X,l)\ll_{A,\theta}X(\log X)^{-A}$
for each fixed $\theta<1$ and every $A>0$, for either $f$.
For logarithmic savings the maximum over $y$ follows by
using a grid, as in Section~\ref{sec:boxes}.

\begin{thm}\label{th:primes}
Fix $0.001\le s_0<0.009$ and $0\le\delta_0\le0.0085s_0$.
Put $Y=X^{1/2+\delta_0}$ and write $\log_X v=(\log v)/\log X$.
Let $\QQ$ consist of the integers $l\le Y$ satisfying both
of the following conditions.
\begin{enumerate}
\item Some $v\mid l$ satisfies
\begin{equation}\label{eq:small}
                    s_0\le\log_X v\le0.009 .
\end{equation}
\item There is a factorisation $l=ude$ such that
$a=\log_X e$, $b=\log_X d$ satisfy
\begin{equation}\label{eq:family}
     a\ge s_0,\quad b\ge1.06a,\quad
              0.1-0.965a\le b\le0.1-0.627a .
\end{equation}
\end{enumerate}
No primality or coprimality is required of these factors.
The divisor $v$ may equal $e$. For $f=\Lambda$ or $\ind_\PP$
and every $A>0$ we have
\begin{equation}\label{eq:prime}
                 \sum_{l\in\QQ}E(f;X,l)
                            \ll_{A,s_0,\delta_0}X(\log X)^{-A}.
\end{equation}
If $s_0=0.001$, then for each fixed $0\le c<1$
\begin{equation}\label{eq:density}
      \liminf_{X\to\infty}
      \frac{|\QQ\cap(cY,Y]|}{(1-c)Y}\ \ge\ 0.1025035 .
\end{equation}
For all the indicated $s_0$ the lower limit is at least
$2.53838(0.009-s_0)$ even for the subfamily with $v=e$
and $d,e$ prime.
\end{thm}

Take $s_0=0.001$, $\delta_0=0.0000085$.
If $\log_X v\in[0.003,0.004]$, take $e=v$. The interval for
$b$ in \eqref{eq:family} always contains $[0.0972,0.0974]$,
as asserted in the abstract. The larger family can use two
different factorisations. For example, a small divisor of
exponent $0.003$ can serve in \eqref{eq:small} while
$a=0.04,b=0.07$ serve in \eqref{eq:family}. This distinction
is used in proving \eqref{eq:density}.
The upper half of the interval of moduli lies entirely beyond
$X^{1/2}$ for sufficiently large $X$ if $\delta_0>0$.
For $s_0=0.0085$ we may take $\delta_0=0.000072$.
The constants in \eqref{eq:prime} may be ineffective.

\begin{cor}\label{cor:smooth}
At the level $0.5000085$, \eqref{eq:prime} holds over all
moduli $l\le Y$ whose $X^{0.009}$-smooth part is at least
$X^{0.112}$. It also holds over all $X^{0.009}$-smooth moduli
$l\le Y$.
\end{cor}
\begin{proof}
Use $s_0=0.001$ and the prime factors in the smooth part,
including multiplicities. Take any one in the interval
\eqref{eq:small} or multiply smaller ones up to the first
crossing of the lower endpoint. Start again with the full
smooth part. Form $e$ by multiplying to the first exponent
$a\ge0.03$, so $a\le0.039$. Use the remaining primes to reach
$b\ge0.1-0.965a$. The width $0.338a$ exceeds $0.009$ and the
lower endpoint exceeds $1.06a$. We have enough factors since
$0.1+0.035\cdot0.039+0.009<0.112$. The classical theorem
handles the small moduli in the second assertion.
\end{proof}

\subsect{Previous estimates}
The position of the maximum over $a$ distinguishes \eqref{eq:prime}
from results for a fixed class, such as those of Bombieri,
Friedlander and Iwaniec \cite{BFI,BFIerr}, Maynard \cite{MayI}
and Li \cite[Theorem 1.1(I)]{LiMulti}.
The maximum is taken even after specifying the whole modulus.
A sum against a well-factorable weight on the moduli also leads
to a different question, as does replacing the primes by a sieve
minorant or majorant. See, for instance, Lichtman \cite{Licht}
and Pascadi \cite{PLevel} for weights on the moduli,
and Li \cite{Li} for sieve bounds.

Maynard's third memoir \cite{May} addresses this freedom directly.
For a fixed positive excess $\delta$ in the exponent, its
Theorem 1.1 gives full freedom with an error term containing
$\delta\pi(x)$, where $\pi(x)$ counts the primes up to $x$.
Theorem 1.2 saves arbitrary powers of the logarithm with three
factors $q_1q_2q_3$, fixing the class modulo $q_1q_2$ as $q_3$
varies. Theorem 1.3 gives full freedom for a minorant.
The obstruction for a balanced bilinear form is described in the
remark at the end of \cite[\S12]{May}. We use his
Propositions 5.1, 5.2 and 5.4 for other ranges. Our conditions
on the sizes of the factors differ from those of his Theorem 1.2.

A recent preprint by Myung \cite[Theorems B3 and B4]{Myung}
announces estimates for the full primes with the maximum inside
the sum, on smooth moduli and on families with five factors.
For instance, Theorem B3 gives the level $0.501$ for
$x^{0.00006}$-smooth moduli. The two families for primes
in Theorem B4 have four prescribed prime factors and
a cofactor. Its three-factor result concerns a particular
smooth fourfold convolution. Some of the levels announced
there exceed ours. Here the three factors when $v=e$ can
have any arithmetic structure. Taking $u,d,v$ all prime
in the example of the abstract gives moduli outside all
three of those families for the primes.
The proof of Theorem~\ref{th:primes} is independent of the
results in that preprint.

\subsect{The local problem}
Write $e(z)=\exp(2\pi i z)$ and $e_q(z)=e(z/q)$.
A quotient inside $e_q$ uses the modular inverse.
Use $n\sim N$ for $N<n\le 2N$. Suppose $q$ is fixed, $t$ is squarefree and
$(t,q)=1$. For a unit $a_t\bmod t$ let
\begin{equation}\label{eq:C}
 C_t(m,n)=\prod_{p\mid t} C_{p,a_t}(m,n),\qquad
 C_{p,a}(m,n)=\ind_{mn\equiv a\bmod p}
                         -\frac{\ind_{p\nmid mn}}{p-1}.
\end{equation}
By orthogonality the product selects precisely the primitive
characters modulo $t$ in the character expansion of the
class test at $t$. This is where we require a new estimate.

\begin{thm}\label{th:local}
Let $R\ge2$ and let $q\ge R^{54}$ be an integer. Assume
\[
   R^{0.95}\le N/q\le R^{1.0001},
      \qquad R^{0.95}\le M/q\le R^{1.027}.
\]
For each squarefree $t\sim R$ coprime to $q$, let $b_t$ be
a unit modulo $q$ and $a_t$ a unit modulo $t$.
For any complex coefficients of modulus at most one,
\begin{equation}\label{eq:local}
 S=\abs{\sum_{\substack{t\sim R\\(t,q)=1\\ t\ {\rm squarefree}}}c_t
      \sum_{\substack{n\sim N,\ m\sim M\\mn\equiv b_t\bmod q}}
         \alpha_n\beta_m C_t(m,n)}
        \ll (MN)^{1/2}R^{1-0.009}.
\end{equation}
The classes may be chosen independently, including when
the $t$ have common factors. The implicit constant is absolute.
\end{thm}

For $MN=x$ the expected scale of the uncentred sum is $x/q$.
The ratio of our bound to this scale is
\begin{equation}\label{eq:ratio}
                   \frac{qR}{\sqrt{x}}R^{-0.009}.
\end{equation}
This explains why the gain is useful even for $N=M=\sqrt x$
and $qR$ slightly beyond $\sqrt x$. Recovering the part
from smaller conductors will use a Siegel--Walfisz condition
and averaging over $q$ in Sections~\ref{sec:boxes}
and~\ref{sec:ranges}. Neither is required in
Theorem~\ref{th:local}.

\subsect{How the argument works}
After one Cauchy--Schwarz inequality, the two copies share
a variable $m$. We parametrise its residue class by a unit
$w$ so that the two remaining coefficients belong to separate
fibres indexed by the two factors $t$. This produces a symmetric matrix.
In a trace of its fourteenth power, Poisson summation leaves
two lists of fourteen frequencies. One list carries a linear
congruence unless the average in $w$ already gives enough
cancellation. A determinant bound counts solutions of this
congruence while leaving a neighbouring pair of frequencies free.
Those two frequencies parametrise a product of Kloosterman sums
at the primes left on the two incident edges. A twelfth moment saves a power even with
a free additive twist. This use of two free frequencies is why
a pointwise estimate for a short sum at the square root of
the remaining modulus is unnecessary.

\section{Crossing the two indices}\label{sec:cross}

Take two integers $t_i,t_j$ occurring in \eqref{eq:local} and
write $b_i=b_{t_i}$, $b_j=b_{t_j}$.
The two simultaneous tests at a common $m$ can be written
\[
           mn_i\equiv b_j,\qquad mn_j\equiv b_i\pmod q .
\]
The crossed indices make the following substitution possible.
There is exactly one $w\in G=(\Z/q\Z)^\times$ for which
\begin{equation}\label{eq:swap}
         n_i\equiv w/b_i,\qquad
         m\equiv b_i b_j/w,\qquad
         n_j\equiv w/b_j\pmod q .
\end{equation}
Indeed, $w=b_i b_j/m$. Thus the set of possible $n_i$
at a given $w$ only depends on the label $i$.

Take $q=11$, $(t_i,t_j)=(5,7)$ and $(b_i,b_j)=(2,6)$.
The choice $w=7$ gives $(n_i,m,n_j)\equiv(9,8,3)$.
The test at $(8,9)$ has class $6$ modulo 11 and uses the
kernel at 7. The test at $(8,3)$ has class $2$ and uses the
kernel at 5. For $a_7=2$ and $a_5=4$, both prime tests hold.
This small example illustrates the indexing only.
The size of $q$ will matter when we count relations among
the frequencies.

\subsect{The matrix}
Let $\chi,\psi$ be fixed real smooth functions supported
in $[1/2,3]$ and equal to one on $[1,2]$.
For each squarefree $t\sim R$ coprime to $q$ use the fibre
\[
  \mathcal I_t(w)=
     \{n\in[N/2,3N]\cap\Z:n\equiv w/b_t\bmod q\}.
\]
Define a real symmetric matrix $B(w)$ on the disjoint union
of the fibres. For $n_i\in\mathcal I_{t_i}(w)$ and
$n_j\in\mathcal I_{t_j}(w)$ its entry is
\begin{equation}\label{eq:matrix}
 \frac{\chi(n_i/N)\chi(n_j/N)}{R}
   \sum_{m\equiv b_i b_j/w\bmod q}
     \psi(m/M)^2 C_{t_j}(m,n_i)C_{t_i}(m,n_j).
\end{equation}
In matrix notation we retain the integer $t$ as part of the index,
even if two fibres have the same elements.
Set $B_0(w)$ equal to $B(w)$ with all blocks for which $(t_i,t_j)>R^{0.046}$ replaced by zero.

\begin{lem}\label{lem:trace}
With the hypotheses of Theorem~\ref{th:local},
\begin{equation}\label{eq:tracepower}
 S^2\ll MNR^2\left\{R^{-0.0189+o(1)}+
      \left(\frac1q\sum_{w\in G}\tr B_0(w)^{14}\right)^{1/14}
                         \right\}.
\end{equation}
\end{lem}
\begin{proof}
Cauchy--Schwarz in $m$ removes $\beta_m$ at cost $O(M)$
in the bound for $S^2$. Majorise the squared sum by extending
the $m$ sum with the weight $\psi(m/M)^2$. Expand and use
\eqref{eq:swap}. With the vector
$z_{t,n}=\overline{c_t}\alpha_n$ on each fibre, putting
$\alpha_n=0$ outside its original interval, the result is
\[
 S^2\ll MR\sum_{w\in G} z^*B(w)z.
\]
To see the order of conjugation, the terms with indices $i,j$
in the quadratic form contribute
$c_{t_i}\overline{c_{t_j}}\overline{\alpha_{n_i}}\alpha_{n_j}$,
as required by the two crossed tests. We have
$\norm z_2^2\ll RN/q$ for every $w$.

On the residue classes modulo $p$ the matrix $C_{p,a}$ is zero
on the zero class and on the units is a permutation matrix
minus the orthogonal projection onto constants. It has operator
norm at most one. This remains true for $C_t$ by the Chinese
remainder theorem and tensor products. On an interval of length $O(N)$ in one
class modulo $q$, a residue modulo $t$ occurs
$O(1+N/(qt))$ times. The linear map repeating coordinates
has norm at most the square root of the largest multiplicity.
The same reasoning applies to $m$. Thus an individual edge
between the $n$ and $m$ fibres, including one smooth factor
at each end, has norm
\begin{equation}\label{eq:edge}
       \ll \big((1+N/(qR))(1+M/(qR))\big)^{1/2}
                  \ll R^{0.0271/2}.
\end{equation}
Each removed block has norm $\ll R^{-1+0.0271}$.
For fixed $t_i$ there are $\ll R^{1-0.046+o(1)}$ choices of
$t_j$ in removed blocks. Indeed sum over the divisors of $t_i$
exceeding $R^{0.046}$. Applying the row sum bound to the symmetric
matrix of block norms shows that the removed matrix has norm
$\ll R^{-0.0189+o(1)}$. Finally
$\norm{B_0(w)}_{\op}^{14}\le\tr B_0(w)^{14}$ by symmetry.
H\"older in $w$ proves \eqref{eq:tracepower}.
\end{proof}

\subsect{The cycle}
Set $l=14$ in the proof of Theorem~\ref{th:local}
and read all indices modulo $l$. A tuple
$\mathbf t=(t_1,\ldots,t_l)$ runs over the squarefree integers
above with $(t_i,t_{i+1})\le R^{0.046}$ for all $i$, including
$i=l$.
Define
\begin{equation}\label{eq:cycle}
 Z(\mathbf t,w)=
 \sum_{\substack{n_i\equiv w/b_i,\ m_i\equiv b_i b_{i+1}/w\bmod q\\
                        1\le i\le l}}\enspace
 \prod_{i=1}^{l}\chi(n_i/N)^2\psi(m_i/M)^2
                  C_{t_{i+1}}(m_i,n_i) C_{t_i}(m_i,n_{i+1}).
\end{equation}
Multiplying the blocks in order gives exactly
\begin{equation}\label{eq:Z}
   \frac1q\sum_{w\in G}\tr B_0(w)^l
        =R^{-l}\sum_{\mathbf t}\frac1q\sum_{w\in G}Z(\mathbf t,w).
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.89cm,y=1cm,
 every node/.style={inner sep=2pt}, thick]
 \foreach \i/\j in {0/{i-1},2/i,4/{i+1},6/{i+2}}{
  \node (n\i) at (\i,0) {$n_{\j}$};}
 \foreach \i/\j in {1/{i-1},3/i,5/{i+1}}{
  \node (n\i) at (\i,-1.15) {$m_{\j}$};}
 \draw[ink] (n0) -- node[above right] {$t_i$} (n1);
 \draw (n1) -- node[above left] {$t_{i-1}$} (n2);
 \draw (n2) -- node[above right] {$t_{i+1}$} (n3);
 \draw[ink] (n3) -- node[above left] {$t_i$} (n4);
 \draw (n4) -- node[above right] {$t_{i+2}$} (n5);
 \draw (n5) -- node[above left] {$t_{i+1}$} (n6);
\end{tikzpicture}
\caption{A portion of \eqref{eq:cycle}. The edge labelled $t$
uses $C_t$. The two edges contributed by the entry $t_i$
are disjoint. At $n_i$ the common primes of the two incident
labels are those of $(t_{i-1},t_{i+1})$.}\label{fig:chain}
\end{figure}

For a fixed tuple and $w$ the sum \eqref{eq:cycle} is a trace
on one fibre of dimension $O(R^{1.0001})$. Estimate
\eqref{eq:edge} on the $2l$ edges gives
\[
          |Z(\mathbf t,w)|\ll R^{1.0001+0.0271l}.
\]
It will be convenient to limit the number of repeated prime
factors in the entire tuple. Write
\[
           B_*=\prod_i t_i,\qquad
           G_*=\frac{B_*}{\operatorname{rad}(B_*)},
           \qquad \operatorname{rad}(n)=\prod_{p\mid n}p.
\]
If $G_*>R^{1.635}$ the radical is at most
$2^l R^{l-1.635}$. For a given radical $d$ the allocation of
its primes to the squarefree entries has at most
$2^{l\omega(d)}=R^{o(1)}$ possibilities, where $\omega(d)$
counts the distinct primes dividing $d$. Thus these tuples
contribute
\begin{equation}\label{eq:repeat}
      O(R^{1.0001+0.0271l-1.635+o(1)})=O(R^{-0.2555+o(1)})
\end{equation}
to \eqref{eq:Z}. We assume $G_*\le R^{1.635}$ from here on.

We prepare two estimates. The first gives cancellation at a
vertex $m_i$ on averaging the frequencies at its two neighbours.
The second controls how many times these frequencies can occur
in solutions of a linear congruence. Their roles will meet
in Section~\ref{sec:finish}.

\section{A maximal twelfth moment at squarefree moduli}\label{sec:moment}

We will encounter different products of primes at different
vertices of the cycle. The moment bound must be proportional
to the product that actually remains at a vertex.
For prime $p$ use the real normalised sum
\[
  K_p(z)=\frac{1}{\sqrt p}\sum_{a\in\F_p^\times} e_p(a+z/a).
\]
Since $|K_p|\le 2$ by the Weil bound \cite[Chapter 11]{IK},
the following centred version is uniformly bounded:
\begin{equation}\label{eq:F}
    L_p(z)=\ind_{p\nmid z}
                  \left(K_p(z)-\frac1{(p-1)\sqrt p}\right),
      \qquad L_D(z)=\prod_{p\mid D}L_p(z)
\end{equation}
for squarefree $D$. For $x\in(\Z/D\Z)^\times$ put
\[
     T_H(x)=\frac1H\sup_{I\subset[-H,H],\,\theta\in\R}
                \abs{\sum_{k\in I}L_D(xk)e(\theta k)} ,
\]
where $I$ runs over intervals. Both choices can depend on $x$.

\begin{prop}\label{prop:moment}
For squarefree $R^{0.27}\le D\le 4R^2$ and
$R^{0.9}\le H\le R^{1.051}$,
\begin{equation}\label{eq:moment}
          \st_{x\bmod D} T_H(x)^{12}
                         \ll D R^{1/2+o(1)}H^{-2}.
\end{equation}
The star restricts the sum to units. The $o(1)$ is uniform.
\end{prop}

For example, at $D\asymp R^2$ and $H=R$, at most
$R^{1/2+12\eta+o(1)}$ multipliers can have $T_H(x)>R^{-\eta}$.
At this length completion in $k$ does not give a pointwise
power saving. We will apply a complete-sum estimate at each
prime after a shift by a product, following the Type I argument
of Kowalski, Michel and Sawin \cite[\S4]{KMS}.
The two issues here are the maximum inside the moment and
the simultaneous treatment of the exceptional sets at all
the prime factors of $D$.

To compare the size of the bound, take $D$ prime of order
$R^2$ and $\ell=6$. The factor $D R^{1/2}$ in
\eqref{eq:moment} is then of order $D^{1+3/(2\ell)}$ as
in the Type I estimate \cite[Theorem 1.3(1)]{FKMS} for
an arbitrary set of multipliers. Here we also allow
a different twist for each multiplier. For bilinear
estimates with composite moduli and separate coefficient
sequences on two intervals see \cite{Pascadi,MQW,BP}.

\subsect{Counting simultaneous conditions}
Let $V=\lfloor\sqrt R\rfloor$. Consider a fixed finite list
of closed algebraic sets in $\mathbb A^d$, given by fixed
integer equations. Codimensions are computed on the generic
fibres over $\Q$. At each $p\mid D$ let $W_p$ denote a choice
from the list, of codimension at least $c_p$, allowing
$c_p=0$ for the whole space.
\begin{lem}\label{lem:box}
The number of integer vectors in $[V,2V)^d$ lying in $W_p$
modulo $p$ for all $p\mid D$ is at most
\begin{equation}\label{eq:box}
              R^{o(1)}V^d\prod_{p\mid D}p^{-c_p/4}.
\end{equation}
The implied constants may depend on the fixed list and $d$.
\end{lem}
\begin{proof}
At a single prime we claim that the admissible vectors can be
covered by a bounded number of sets with the following property.
In each set there are $c_p$ coordinate indices $j$ such that
for fixed preceding coordinates $1,\ldots,j-1$, coordinate
$j$ has only a bounded number of choices modulo $p$.
The order of coordinates is the same at every prime.
It suffices to do this outside a fixed finite set of primes,
as ignoring those only changes the constant.

Here is an induction in $d$ for any member $W$ of the list
of codimension at least $c>0$. An empty generic fibre gives
no solutions at sufficiently large primes by clearing
denominators in an expression of one in the ideal.
The case $d=1$ follows from the polynomial root bound.
Regard the defining equations as polynomials in the last
coordinate. Where all their coefficients vanish the prefix
lies in a fixed algebraic set $S$ of dimension at most $d-c-1$,
since $S\times\mathbb A^1\subset W$. Use induction on $S$.
Elsewhere the last coordinate has a bounded number of choices.
The prefix lies in the closure of the projection of $W$,
of dimension at most $d-c$. Over $\overline{\Q}$ this closure
is cut out by the elimination ideal, and projection cannot
increase dimension \cite[Chapters 3 and 9]{CLO}.
The ideal can be computed over $\Q$ by elimination with
a lexicographic order. Clear denominators in expressions
for its generators in the original ideal. Thus its equations
are necessary for the prefix modulo every sufficiently
large prime. Induction on this closure
therefore gives $c-1$ preceding indices. These two alternatives
prove the claim. Only a fixed finite number of systems is used
throughout this induction.

For each choice of a covering set at every prime write $D_j$
for the product of those primes which constrain the $j$-th
coordinate. Given a prefix, the Chinese remainder theorem
gives at most $C^{\omega(D)}(1+V/D_j)$ choices of the next
integer for some constant $C$. The number of choices of covering
sets is also $R^{o(1)}$. Finally
$\min(V,D_j)\gg D_j^{1/4}$ since $D_j\le4R^2$.
Multiply the coordinate bounds and use
$\prod_j D_j=\prod_{p\mid D} p^{c_p}$.
\end{proof}

\subsect{Complete sums on a hyperplane}
For $b\in(\Z/D\Z)^\times$ and $y\bmod D$ let
\[
    F(b,y)=\sup_{\lambda\in\R}
          \abs{\sum_{V\le v<2V}L_D(b(y+v))e(\lambda v)} .
\]
Let $P(\lambda)$ be the sum inside the absolute value.
Its sixth power has at most $6V+1$ frequencies. By
Cauchy--Schwarz on the coefficients and Parseval,
\begin{equation}\label{eq:sup}
 \sup_\lambda |P(\lambda)|^{12}
            \le (6V+1)\int_0^1 |P(\lambda)|^{12}\dd\lambda .
\end{equation}
The integral, when expanded, imposes the integer equation
\begin{equation}\label{eq:hyperplane}
                v_1+\cdots+v_6=v_7+\cdots+v_{12}.
\end{equation}
This removes one variable before we estimate the contributions
from the different primes.

For $\mathbf v\in[V,2V)^{12}\cap\Z^{12}$ write
\[
   \mathcal C_p(\mathbf v)
       =\sum_{b\in\F_p^\times}\sum_{y\in\F_p}
                           \prod_{i=1}^{12} L_p(b(y+v_i)).
\]
We use the estimate for the complete sum (4.10) in
\cite[Theorems 4.3 and 4.4]{KMS}, with the numbering of
version 5, rank two and $\ell=6$. The argument is independent
of their corrected Theorem 4.1. The tuple of characters is
trivial and hence has Property NIO by
\cite[Example 2.2(3)]{KMS}. The conjugations on the last six
factors do not affect these real sums. There are fixed
exceptional varieties $V_\Delta\subset W$ over $\Z$ of
codimensions at least $6$ and $\lceil(6-1)/2\rceil=3$,
respectively, such that for sufficiently large $p$,
\begin{equation}\label{eq:complete}
  |\mathcal C_p(\mathbf v)|\ll
   \begin{cases}
     p & \mathbf v\notin W,\\
     p^{3/2} & \mathbf v\in W\setminus V_\Delta,\\
     p^2 & \mathbf v\in V_\Delta .
   \end{cases}
\end{equation}
In applying the cited result we may replace $K_p$ by $L_p$.
For the at most twelve $y$ with a zero argument we lose
$O(p)$ in all by boundedness, irrespective of the extension
used at zero. Our convention is $K_p(0)=-1/\sqrt p$ and
$L_p(0)=0$. Elsewhere the change is $O(p^{-3/2})$ per summand.
A more general stratification theorem for trace functions
appears in \cite[Proposition 9.2]{FKMS}.

Eliminating $v_{12}$ by \eqref{eq:hyperplane} leaves two
fixed exceptional sets of codimension at least $5$ and $2$
in eleven variables, respectively. Indeed restriction to a
hyperplane can decrease codimension by at most one.
On summing the expanded integral over $b,y$, the Chinese
remainder theorem gives the product of the $\mathcal C_p$.
Choose one of the three bounds in \eqref{eq:complete} at
each $p$. Relative to $O(p)$ the two possible extra costs
are $p^{1/2}$ and $p$. Lemma~\ref{lem:box} absorbs both,
since $2/4=1/2$ and $5/4\ge1$. There are at most
$3^{\omega(D)}=R^{o(1)}$ choices of cases. The bounded primes
cost at most a constant. The factor $V$ in \eqref{eq:sup}
now gives
\begin{equation}\label{eq:grid}
                \st_{b\bmod D}\sum_{y\bmod D}F(b,y)^{12}
                        \ll R^{o(1)}D V^{12}.
\end{equation}

\subsect{Shifting the interval}
Take $U=\lfloor H/(20V)\rfloor$. First suppose $8HU<D$.
Fix any set $\mathcal X$ of $J$ units modulo $D$.
For each $x\in\mathcal X$ replace the summation variable in
$T_H(x)$ by $k+uv$, where $U\le u<2U$, $(u,D)=1$ and
$V\le v<2V$. Average over $u,v$. There are
$U\varphi(D)/D+O(2^{\omega(D)})=U R^{-o(1)}$ choices of $u$.
We may keep $|k|\le 2H$ and impose the restriction
$k+uv\in I$ with its phase by a finite Fourier expansion of
$\ind_I(t)e(\theta t)$ on centred representatives of a cyclic
group of order $\lceil16H\rceil$. No wrap occurs. The sum of
the absolute values of its normalised coefficients is
$O(\log(2H))$ by the geometric progression bound, uniformly
in $I,\theta$. The phase in $v$ is linear at each frequency.
Hence
\begin{equation}\label{eq:rho}
    \sum_{x\in\mathcal X}T_H(x)
      \ll \frac{R^{o(1)}}{HUV}
               \st_{b\bmod D}\sum_{y\bmod D}\rho(b,y) F(b,y),
\end{equation}
where $\rho$ counts the representations
\[
        (b,y)=(xu,k/u)\pmod D,\qquad
        x\in\mathcal X,\quad U\le u<2U,\quad
          (u,D)=1,\quad |k|\le2H .
\]

Clearly $\sum\rho\ll JUH$. We claim $\sum\rho^2\ll JUH\log(2H)$.
In a collision $ku'\equiv k'u\bmod D$ implies equality since
$8HU<D$. For $k=0$ we have $k'=0$ and there are
$O(JU^2)$ choices, as $x'$ is determined. Otherwise for fixed
$k,u$ the number of pairs $k',u'$ is $O((k,u))$ by dividing
the equality by the greatest common divisor. The sum of these
bounds is $O(HU\log(2H))$ on summing first over common divisors.
Again $x,u,u'$ determine $x'$.

Apply H\"older to $\rho,\rho^2,F^{12}$ with powers
$10/12,1/12,1/12$ on the right of \eqref{eq:rho}. By
\eqref{eq:grid},
\[
    \sum_{x\in\mathcal X}T_H(x)\ll
          R^{o(1)}J^{11/12}
                         \left(\frac{D}{H U}\right)^{1/12}.
\]
Use the estimate on dyadic sets $t\le T_H(x)<2t$ from $R^{-1}$
up to $R^{o(1)}$. The terms below $R^{-1}$ are negligible.
This gives \eqref{eq:moment} since $U\asymp H/V$.

Finally suppose $8HU\ge D$. The unnormalised additive
Fourier transform of $L_p$ is $O(\sqrt p)$ by orthogonality
in the definition of $K_p$. The Chinese remainder theorem
and completion, in pieces of length at most $D$, give
\[
  T_H(x)\ll R^{o(1)}(\sqrt D/H+D^{-1/2})
        \ll R^{o(1)}(R^{-1/4}+R^{-0.135}).
\]
Here the logarithmic bound for the Fourier coefficients of a
twisted interval again applies. Raising to the twelfth power
suffices since $R^{1/2}H^{-2}\ge R^{-1.602}$.
This proves Proposition~\ref{prop:moment}.

\section{Counting a congruence with two frequencies free}\label{sec:det}

A relation among the frequencies at the $n_i$ will have
coefficients $(b_i t_{i-1}t_{i+1})^{-1}$ modulo a large
divisor of $q$. The residues $b_i$ are arbitrary. If we have
chosen $t_1,\ldots,t_i$, however, the next coefficient involves
the fresh factor $t_{i+1}$ only through its denominator.
Its arbitrary residue $b_{i+1}$ first enters one step later.
This is the reason for leaving the two ends of the list free.

\begin{lem}\label{lem:new}
Suppose $q'\ge R^{25}$, $R\le H\le R^{1.0501}$,
$0\le d\le11$ and $u_1,\ldots,u_d$ are residues modulo $q'$.
There is a positive integer $E=O(R^{30})$ such that, for
every integer $t\sim R$ coprime to $q'$,
\begin{equation}\label{eq:fresh}
     h/t\equiv \sum_{j=1}^d a_j u_j\bmod q',
       \qquad |h|,|a_j|\le 2H
      \quad\Longrightarrow\quad t\mid E h.
\end{equation}
The assertion holds for all sufficiently large $R$, uniformly
in $q'$ and the residues.
\end{lem}
\begin{proof}
Consider all solutions of the congruence as $t$ varies and
choose a maximal linearly independent set of coefficient
vectors $(a_j)$ over $\Q$. Denote their number by $r\le d$,
their associated fractions by $h_\nu^*/t_\nu^*$ and a nonzero
minor of order $r$ by $D$. For any other coefficient vector
of a solution, Cramer's rule gives an integral vector relation,
and hence
\[
           D h/t\equiv
               \sum_{\nu=1}^r D_\nu h_\nu^*/t_\nu^*
                                         \pmod {q'} ,
       \qquad |D|,|D_\nu|\le r!(2H)^r .
\]
No inverse of $D$ modulo $q'$ is used. After multiplying by
$t\prod_\nu t_\nu^*$ the difference is an integer of size
$O((HR)^{r+1})\ll R^{24.6012}<q'$ for sufficiently large $R$.
Thus we have equality of rational numbers. The claimed
divisibility follows with $E=|D|\prod_\nu t_\nu^*$.
The empty minor is one when $r=0$.
\end{proof}

From now on $q'$ is a divisor of $q$. As in Section~\ref{sec:cross},
the subscripts on $t_i$ are indices, and $b_i$ is the fixed
residue assigned to $t_i$.
At each vertex the labels of its two incident edges can have
a common divisor. Write
\begin{equation}\label{eq:fg}
           f_i=(t_{i-1},t_{i+1}),\qquad
           g_i=(t_i,t_{i+1})\le R^{0.046}.
\end{equation}
In the next section we will see that $f_i$ must divide $h_i$,
at the cost of a factor $f_i$ in the estimate of the Fourier
coefficient. The next lemma pays this cost at the interior
indices.

For a tuple $\mathbf t$ let $\mathcal M(\mathbf t)$ be the
largest multiplicity of any residue modulo $q'$ as a value of
\begin{equation}\label{eq:path}
             \sum_{i=2}^{13}\frac{h_i}{b_i t_{i-1}t_{i+1}},
                        \qquad |h_i|\le H,\quad f_i\mid h_i .
\end{equation}
\begin{lem}\label{lem:path}
Under the hypotheses on $q',H$ of Lemma~\ref{lem:new},
\begin{equation}\label{eq:ordinary}
  R^{-14}\sum_{\mathbf t}\mathcal M(\mathbf t)
                      \prod_{i=2}^{13} f_i
       \ll R^{o(1)}(H/R)^{12}.
\end{equation}
One may sum over all tuples of the squarefree labels in
Theorem~\ref{th:local}.
\end{lem}
\begin{proof}
Fix $t_1,t_2$ and reveal $t_3,\ldots,t_{14}$ in order.
At step $i$ we add $C h_i/t_{i+1}$ with $C=(b_i t_{i-1})^{-1}$
already fixed. For two representations of the same target residue,
their difference in the new numerator satisfies
\eqref{eq:fresh} with the previous $i-2$ coefficients divided by
$C$ and a possible change of sign. The integer $E$ is independent
of the next label $t=t_{i+1}$. Write $f=(t,t_{i-1})$.
Two possible values $h,h'$ of the numerator satisfy
\[
           t\mid E(h-h'),\qquad f\mid h,\qquad f\mid h'.
\]
Thus $h/f-h'/f$ is divisible by $(t/f)/\gcd(t/f,E)$.
There are $O((H/R)\gcd(t/f,E))$ possible values of $h$
since $H\ge R$. For each one the preceding multiplicity
is bounded by the preceding maximum. To include the new
weight $f$, use
\[
      \sum_{t\sim R} f\cdot\gcd(t/f,E)
            \le\sum_{d\mid t_{i-1}}d\sum_{v\le2R/d}(v,E)
            \ll R\,\tau(t_{i-1})\tau(E)=R^{1+o(1)}.
\]
We have used the divisor bound for integers polynomial in $R$.
Thus the average of the weighted maximum, with weight $1/R$
on the next integer, grows by a factor $O(R^{o(1)}H/R)$.
Iterate this bound twelve times, starting with multiplicity
one. The normalised sum over the first two integers is bounded.
\end{proof}

After fixing $h_1,h_{14}$, the congruence
\[
                \sum_{i=1}^{14}\frac{h_i}{b_i t_{i-1}t_{i+1}}
                            =0\bmod q'
\]
has at most $\mathcal M(\mathbf t)$ completions under the
interior restrictions in \eqref{eq:path}. The bound is uniform
in the target residue, even though the two omitted coefficients
themselves involve the last label.
We may therefore sum any nonnegative weight on $h_1,h_{14}$
depending on the entire tuple, provided we have a uniform
bound for that sum of weights. We will apply this observation
after rotating the cycle to put a chosen pair in these positions.

\section{Fourier expansion of the cycle}\label{sec:poisson}

We return to \eqref{eq:Z}. We have $G_*\le R^{1.635}$ and
$g_i\le R^{0.046}$. Put
\begin{gather*}
    K_N=N/q,\quad K_M=M/q,\qquad
    H_N=R^{2.0001}/K_N,\quad H_M=R^{2.0001}/K_M,\\
    R\le H_N\le R^{1.0501},\qquad R^{0.9731}\le H_M\le R^{1.0501}.
\end{gather*}
The periods of the kernels at $n_i,m_i$ can be taken to be
\[
           U_i=t_{i-1}t_{i+1},\qquad V_i=t_i t_{i+1}.
\]
We keep the product even where the least common multiple
is smaller.

\subsect{Normalisation}
For a smooth function $f$ of compact support use
$\widehat f(t)=\int_\R f(u)e(-tu)\dd u$.
If $(q,U)=1$, summation on the classes $n\equiv v\bmod q$,
$n\equiv z\bmod U$ gives
\[
  \sum_{\substack{n\equiv v\bmod q\\n\equiv z\bmod U}} f(n/N)
        = \frac{N}{qU}\sum_{h\in\Z}
          \widehat f(hN/(qU)) e_q(hv/U)e_U(hz/q).
\]
Thus summing over $z$ with a periodic weight gives $N/q$
times a \emph{normalised} finite transform.
Write $\mathcal F(\mathbf h,\mathbf k)$ for the average over
$z_i\bmod U_i$, $y_i\bmod V_i$ of
\[
  \prod_{i=1}^{14} C_{t_{i+1}}(y_i,z_i)C_{t_i}(y_i,z_{i+1})
                   e_{U_i}(h_i z_i/q)e_{V_i}(k_i y_i/q).
\]
With $b_i$ as in \eqref{eq:swap}, set
\begin{equation}\label{eq:AB}
     A=\sum_i\frac{h_i}{b_i U_i},\qquad
     B=\sum_i\frac{k_i b_i b_{i+1}}{V_i}\pmod q .
\end{equation}
The two smooth weights in \eqref{eq:cycle} give
\[
 W(\mathbf h,\mathbf k)=\prod_i
       \widehat{\chi^2}(h_i K_N/U_i)
       \widehat{\psi^2}(k_i K_M/V_i).
\]
Poisson summation now reads
\begin{equation}\label{eq:poisson}
 Z(\mathbf t,w)=
       (K_N K_M)^{14}\sum_{\mathbf h,\mathbf k}
              W(\mathbf h,\mathbf k)
              \mathcal F(\mathbf h,\mathbf k)e_q(Aw+B/w).
\end{equation}
Truncating at $|h_i|\le H_N$, $|k_i|\le H_M$ costs
$O_C(R^{-C})$ for each fixed $C$. Indeed the corresponding
arguments of the transforms at these thresholds are
$\gg R^{0.0001}$ and all other costs, even after summing
the remaining variables absolutely, are polynomial in $R$.
Individual factors of $W$ have uniformly bounded sup norm
and total variation as functions of their respective frequencies.

\subsect{The local graph at a prime}
Separate the finite average over primes by the Chinese
remainder theorem. For each prime $p\mid B_*$ retain the edges
of Figure~\ref{fig:chain}, around the whole cycle, whose
labels are divisible by $p$. At every vertex of degree two
the chosen period contains $p^2$, whereas the kernels depend
only on the class modulo $p$. Summing over the lifts implies
\begin{equation}\label{eq:multiple}
                  f_i\mid h_i,\qquad g_i\mid k_i
                           \qquad(1\le i\le14).
\end{equation}
For example, if the labels at $n_i$ are 15 and 21 then
$3\mid h_i$. The class assigned at 3 may differ between the
two labels. The divisibility follows from periodicity alone.

At this prime the connected components with at least one edge
are paths or the entire cycle. Distinct components have disjoint
vertices and independent residue variables. We treat paths
of one edge first. Call such an edge isolated at $p$.
The normalised local transform of this edge is
\begin{equation}\label{eq:kernel}
 \frac1{p^2}\sum_{x,y\bmod p}C_{p,a}(x,y)e_p(\lambda h x+\mu k y)
       =\begin{cases}
           p^{-3/2}L_p(a\lambda\mu hk) & p\nmid h,\\
           0 & p\mid h .
         \end{cases}
\end{equation}
Here $h$ is attached to the $n$ vertex and $k$ to the $m$
vertex. The units $\lambda,\mu$ include the inverse of $q$
and the inverses of the prime-to-$p$ parts of the two periods.
The formula follows by restricting the first term to $y=a/x$
and using the product of two sums over units for the second
term. When either frequency vanishes modulo $p$ the two terms
cancel.

We extract the size $p^{-3/2}$ per edge in the local graph,
even on components where we have yet to estimate the sum.
There are two edges for each occurrence of $p$ in a label.
This accounts for the scale
\begin{equation}\label{eq:scale}
      P(\mathbf t)=(K_NK_M)^{14}\prod_{i=1}^{14}t_i^{-3}
             \ll \frac{R^{14+0.0028}}{(H_N H_M)^{14}}.
\end{equation}

\subsect{Keeping the phases on longer paths}
We need the sum over the $k_i$ to separate, even when a
prime occurs many times. Fix $\mathbf h$ satisfying
\eqref{eq:multiple}. After the extraction in \eqref{eq:scale},
the factors from components of two or more edges have an
expansion of the form
\begin{equation}\label{eq:additive}
     \sum_\nu c_\nu\prod_j e(\theta_{\nu j} k_j),
             \qquad
                  \sum_\nu |c_\nu|\ll R^{o(1)}\prod_i f_i g_i .
\end{equation}
The coefficients and frequencies in this expansion are
independent of $w$.

Indeed, use the local residues themselves as summation
indices $\nu$, leaving the phases in $k_j$ intact. The sum
of the absolute values of the coefficients before extraction
is bounded by the average of the absolute product of the
kernels. For a path of $s\ge2$ edges this average is at most
$(2/p)^s$. Summing over the variable at a leaf costs at most
$2/p$ uniformly in its neighbour. Thus the loss relative to
the extracted scale is at most
$2^s p^{s/2}\le 2^s p^{s-1}$. There are exactly $s-1$ vertices
of degree two on the path. For a full cycle of $s=28$ edges
delete one factor of modulus at most one before summing the
path. The loss is at most $2^{s-1}p^{s/2+1}\le 2^{s-1}p^s$,
and all $s$ vertices have degree two. Each such vertex
contributes one $p$ to $\prod f_i g_i$. Since $B_*$ is
polynomial in $R$, the accumulated factors of two cost
$R^{o(1)}$. This proves \eqref{eq:additive}.
The factors $L_p$ from isolated edges are still present
and their product is also $O(R^{o(1)})$ in absolute value.

\subsect{The average in the unit $w$}
Put $d=q/(A,B,q)$. Reduction to modulus $d$ and the Weil
bound for ordinary Kloosterman sums to a composite modulus
\cite[Lemma 10.4]{May} give
\begin{equation}\label{eq:Weil}
   \frac1q\abs{\sum_{w\in G}e_q(Aw+B/w)}
                  \le \frac{\tau(d)}{\sqrt d}.
\end{equation}
Indeed, reduction gives $\varphi(q)/\varphi(d)$ lifts per unit
and $\varphi(q)/q\le\varphi(d)/d$. In particular, if
$q/(A,q)>R^{29}$, the bound is $O(R^{-14.5+o(1)})$ even
when $q$ is arbitrarily large. This condition depends on
$\mathbf h$ only. Take absolute values after the average in
$w$. By \eqref{eq:multiple} the number of frequency choices
is $O((H_NH_M)^{14}/\prod_i f_i g_i)$, as $H_N\ge R$,
$f_i\le2R$ and $H_M\ge R^{0.9731}>g_i$. Thus
\eqref{eq:scale} and \eqref{eq:additive} give a contribution
to \eqref{eq:Z} of
\begin{equation}\label{eq:generic}
                      O(R^{-0.4972+o(1)}).
\end{equation}

For $q/(A,q)\le R^{29}$ the relation
\begin{equation}\label{eq:A}
                             A=0\bmod q'
\end{equation}
holds for one of $R^{o(1)}$ divisors $q'\ge R^{25}$ of $q$
on a list independent of the tuple. If $q$ has a prime
divisor greater than $R^{54}$, any one such prime suffices.
Otherwise multiply prime factors of $q$, with multiplicity,
up to the first product $d_0\ge R^{54}$. Then $d_0\le R^{108}$.
List the divisors $q'$ of $d_0$ with $d_0/q'\le R^{29}$.
The list contains $(A,d_0)$ and has the stated size.
This construction avoids a loss depending on $\tau(q)$.

\section{Using the two free frequencies}\label{sec:finish}

We finish Theorem~\ref{th:local}. Keep the frequencies
$\mathbf h$ for which $q/(A,q)\le R^{29}$ and $f_i\mid h_i$.
First bound the sum over $\mathbf k$ and average in $w$ for
each such $\mathbf h$. We will only then use \eqref{eq:A}.
This order lets us retain the phases in the $\mathbf k$ sums.

\subsect{Two frequencies for the mean square}
Write $k_j=g_j v_j$ and
\[
           H_j=H_M/g_j,\qquad
             R^{0.9271}\le H_j\le R^{1.0501}.
\]
Fix a term of \eqref{eq:additive}. Each $v_j$ now gives a
separate sum, which we normalise as
\begin{equation}\label{eq:G}
     G_j(w)=\frac{1}{H_j}\sum_{|v|\le H_j}
        \gamma_j(v)e(g_j\theta_{\nu j} v)
          e_q\left(\frac{g_j v b_j b_{j+1}}{w t_jt_{j+1}}\right).
\end{equation}
The coefficients contain the smooth transform and the isolated
factors from \eqref{eq:kernel}. In particular they are
$O(R^{o(1)})$ and independent of $w$.
In the mean square of $G_j$ we replace $w$ by its inverse
and extend to all residues modulo $q$. Orthogonality gives
\[
           \frac1q\sum_{w\in G}|G_j(w)|^2\ll R^{o(1)}/H_j
\]
since $g_j b_j b_{j+1}/(t_jt_{j+1})$ is a unit and $2H_j<q$.
Use this and Cauchy--Schwarz on the first two factors.
Their product in mean absolute value is $\ll R^{-0.9271+o(1)}$.
When the normalisations of the fourteen sums are restored,
the $g_j$ in \eqref{eq:additive} cancel against
$\prod H_j/H_M^{14}$.

\subsect{The remaining twelve factors}
Write $P_j(h_j,h_{j+1})$ for the supremum of $|G_j(w)|$
over $w$ and all real values of the additive twist
$\theta_{\nu j}$. Indeed the isolated edges at $m_j$ only
use these two $h$ variables, and the longer paths enter
through the twist. The product over $3\le j\le14$ in
absolute value is at most the arithmetic mean of the
$P_j^{12}$. For clarity, write $\mathcal K(\mathbf t,\mathbf h)$
for the contribution at fixed $\mathbf t,\mathbf h$ in
\eqref{eq:poisson}, summed over the truncated $\mathbf k$
and averaged over $w\in G$ with weight $1/q$. We have shown
\begin{equation}\label{eq:kfixed}
 |\mathcal K(\mathbf t,\mathbf h)|\ll
  P(\mathbf t) H_M^{14} R^{-0.9271+o(1)}
       \left(\prod_i f_i\right)
       \sum_{j=3}^{14} P_j(h_j,h_{j+1})^{12}.
\end{equation}
Here $P(\mathbf t)$ is the scale in \eqref{eq:scale}.
We now estimate a single summand.

The vertex $m_j$ has neighbours $n_j$ and $n_{j+1}$.
The isolated primes on its two edges are precisely the prime
factors of
\begin{equation}\label{eq:remaining}
  d_1=\frac{t_{j+1}}{\lcm(f_j,g_j)},\qquad
  d_2=\frac{t_j}{\lcm(f_{j+1},g_j)},\qquad
                            D=d_1d_2 .
\end{equation}
Indeed, for the first edge the other label at $n_j$ is
$t_{j-1}$, and the other label at $m_j$ is $t_j$.
One must exclude the primes shared at either end.
The same reasoning applies to the second edge. The two
remaining factors are coprime and $D$ is squarefree.

The pairs of positions defining $f_j$ and $f_{j+1}$ in
\eqref{eq:fg} are disjoint. A prime in both occurs at least
four times in the tuple. Thus $f_j f_{j+1}\mid G_*$ and
\begin{equation}\label{eq:D}
       4R^2\ge D\ge R^2/(G_*g_j^2)\ge R^{0.273}.
\end{equation}
The isolated factors in $\gamma_j(v)$ multiply to $L_D(xv)$
for a suitable unit $x\bmod D$, unless an isolated factor
vanishes identically. By \eqref{eq:kernel} there are units
$\lambda_j\bmod d_1$ and $\mu_j\bmod d_2$ depending only on
the tuple, the classes and $q$, such that
\begin{equation}\label{eq:x}
            x\equiv\lambda_j h_j\bmod d_1,\qquad
            x\equiv\mu_j h_{j+1}\bmod d_2 .
\end{equation}
The multipliers include $g_j$, coprime to $D$.
If either displayed residue fails to be a unit, the
contribution is zero. Partial summation in \eqref{eq:G}
therefore gives
\[
                  P_j(h_j,h_{j+1})\ll T_{H_j}(x)
\]
with precisely the maximum of Section~\ref{sec:moment}.

The numerator $h_j$ is already a multiple of $f_j$.
We have $(f_j,d_1)=1$ and $f_j d_1\le 2R$.
Thus for given $x$ and $|h_j|\le H_N$, the first congruence
in \eqref{eq:x} leaves $O(H_N/(f_j d_1))$ choices.
The second leaves $O(H_N/(f_{j+1}d_2))$ choices.
Consequently Proposition~\ref{prop:moment} gives
\begin{align}
 & f_j f_{j+1}
  \sum_{\substack{|h_j|,|h_{j+1}|\le H_N\\f_j\mid h_j,\ f_{j+1}\mid h_{j+1}}}
         P_j(h_j,h_{j+1})^{12}
     \ll \frac{H_N^2}{D}\frac{D R^{1/2+o(1)}}{H_j^2}
                   \notag\\
 &\hspace{40mm}\ll
     (H_N/R)^2 R^{2.5-2\cdot0.9271+o(1)} .\label{eq:free}
\end{align}
The dependence on the reduced modulus $D$ has cancelled.
The bound is uniform in all choices of phases from the longer
paths, even when they depend on other frequencies.

\subsect{Putting the congruence back}
Rotate indices so that $j=14$. Once $h_{14},h_1$ are
fixed, the target for the other twelve variables is fixed
in \eqref{eq:path}. For each $q'$ on the list after
\eqref{eq:A}, the number of completions is at most
$\mathcal M(\mathbf t)$ of Lemma~\ref{lem:path}, with $H=H_N$.
We may sum nonnegative majorants for the different $q'$.

In the $j=14$ summand in \eqref{eq:kfixed} we thus have
\[
  \sum_{\substack{|h_i|\le H_N,\, f_i\mid h_i\\A\equiv0\bmod q'}}
    \left(\prod_i f_i\right)P_{14}(h_{14},h_1)^{12}
  \le \mathcal M(\mathbf t)\left(\prod_{i=2}^{13} f_i\right)
       f_{14}f_1\sum_{h_{14},h_1} P_{14}(h_{14},h_1)^{12},
\]
with the endpoint restrictions of \eqref{eq:free}.
First apply \eqref{eq:free} at this fixed tuple, then average
over tuples by \eqref{eq:ordinary}. Using \eqref{eq:scale}
and summing over the list of $q'$ gives the following bound
for the contribution to \eqref{eq:Z}.
\begin{align*}
 &\ll \frac{R^{14+0.0028}}{(H_N H_M)^{14}}\,
          H_M^{14}\, R^{-0.9271}
            \left(\frac{H_N}{R}\right)^{12}
            \left(\frac{H_N}{R}\right)^2
                  R^{2.5-2\cdot0.9271+o(1)}\\
 &\ll R^{0.0028+2.5-3\cdot0.9271+o(1)}
       =R^{-0.2785+o(1)}.
\end{align*}
Combining this with \eqref{eq:generic} and \eqref{eq:repeat}
gives
\[
         \frac1q\sum_{w\in G}\tr B_0(w)^{14}\ll R^{-0.254}.
\]
By \eqref{eq:tracepower} this proves Theorem~\ref{th:local},
since $0.254/28>0.009$ and $0.0189/2>0.009$.

\section{From primes to products}\label{sec:boxes}

We now prove \eqref{eq:prime}. We include the reduction to
products to specify the uniformity in the endpoint, the
residue class and the divisor conditions.
Throughout this part $L=\log X$.
For any sequence $g$ of finite support write
\[
  I_v(n)=\ind_{n\equiv a\bmod v},\qquad
  J_v(n)=\frac{\ind_{(n,v)=1}}{\varphi(v)},\qquad
  \Delta_v=I_v-J_v,
\]
\[
  \mathcal E(g;v)=\max_{(a,v)=1}\abs{\sum_n g(n)\Delta_v(n)}.
\]
We use the same letter $a$ for its projections to divisors of $v$.

\subsect{Dyadic products}
First take $f=\Lambda$. The classical Bombieri--Vinogradov
theorem \cite{Bomb,IK} handles $l\le X^{1/2}L^{-B}$ for $B$
sufficiently large in terms of $A$.
We may replace $y$ by a grid of spacing $X L^{-D}$ with
$D>A+5$, and drop $n\le X L^{-D}$. Indeed the cost after
summing over the moduli is
\[
     \ll L\sum_{l\le Y}
             \left(\frac{X L^{-D}}{\varphi(l)}+1\right)
      \ll X L^{2-D}+YL .
\]
For the grid we may sum over all endpoints and ask for
arbitrarily large logarithmic savings at each.

We use six pairs of factors so that the upper bound on the
M\"obius variables remains below $x^{1/5}$ even on boxes
of scale $x$ slightly smaller than $X$.
On $n\le X$ use Heath-Brown's identity \cite{HB} in the form
\begin{equation}\label{eq:HB}
  \Lambda=\sum_{j=1}^6(-1)^{j-1}\binom{6}{j}
       \mu_{\le X^{1/6}}^{*j}*1^{*(j-1)}*\log ,
\end{equation}
where $*$ denotes Dirichlet convolution, $1$ the constant
sequence and $\mu_{\le Z}(n)=\mu(n)\ind_{n\le Z}$.
Indeed $(\ind_{\{1\}}-\mu_{\le X^{1/6}}*1)^{*6}$
vanishes up to $X$, and $\Lambda*1=\log$.

Use nonnegative smooth partitions on the factors of
\eqref{eq:HB}, supported on intervals of ratio
$1+O(L^{-E})$, with $E$ large in terms of $A,D$.
On a M\"obius variable retain the original sharp upper bound.
Divide the logarithm by $L$ for the moment.
On each free variable, measured in units of its scale, the
weights are supported in $[1,2]$ and have derivative bounds
\begin{equation}\label{eq:gevrey}
       \|\psi^{(j)}\|_\infty\ll ((j+1)L)^{C j}
                              \qquad (j\ge0),
\end{equation}
where $C$ depends on $E$. For example take differences of
successive dilates of a monotone smooth cutoff of Gevrey
order two, with transition width comparable to $L^{-E}$,
using the ratio $1+L^{-E}$ between dilations.
Such a cutoff is obtained by integrating the normalised bump
$\exp(-1/(t(1-t)))$ on $0<t<1$, extended by zero.
Its derivative estimates follow by Cauchy's formula on
discs of radius a small multiple of $\min(t,1-t)$.
On each disc the exponential is bounded by
$\exp(-c/\min(t,1-t))$ for some $c>0$.
This also gives \eqref{eq:gevrey} after scaling and
multiplication by the normalised logarithm where present.
One can extend all partitions slightly past the endpoints
$1,X$ before discarding boxes empty of integers.

The boxes meeting a boundary on the product can be discarded
together. Their total absolute contribution at each integer
is bounded by $O(L\tau_{12}(n))$ by the partitions of unity.
Here $\tau_k$ is the $k$-fold divisor function and $\tau=\tau_2$.
The product is confined to intervals of relative width
$O(L^{-E})$ at the two boundaries. Apply
\cite[Lemma 10.9]{May} with shift zero in containing intervals
of lengths comparable to the indicated widths, which are
$\ge X^{0.99}$, with $l\le X^{0.51}$. This gives a bound
$O(X L^{C_0-E})$ after summing over $l$. The same bound holds
for $J_l$ by averaging over the reduced classes.
We used $\tau_{12}\le\tau^{12}$ and
$\sum_{l\le Y}\tau(l)^C/l\ll L^{O_C(1)}$.
Here $C_0$ is independent of $E$. We may take $E$ sufficiently
large even after allowing for the number of grid points.

The number of remaining boxes is a fixed power of $L$ at most.
Let $x$ be the product of their scale parameters in one box,
so $XL^{-O(1)}\le x\ll X$. Every group of variables of
combined scale $N$ lies in a single dyadic interval $n\sim N$
after, if necessary, an arbitrarily small decrease of the
starting point of each partition interval. We choose the
scales this way before defining $x$. Their product and each
subproduct change by factors $1+O(L^{-E})$ only.
A factor supported only at the integer one is absorbed into
a scalar and given scale one. Thus all exponents of the
remaining scales are nonnegative.
Coefficients of a group are bounded by a fixed power of $\tau$
up to constant factors. We may absorb such constants by scaling.

\subsect{Siegel--Walfisz for the groups}
When $N\ge x^{0.4}$ we use the condition
\begin{equation}\label{eq:sw}
 \abs{\sum_{\substack{n\sim N\\(n,e)=1}}\alpha_n\Delta_v(n)}
        \ll_{C} \frac{N\tau(e)^{O(1)}}{(\log N)^C},
 \qquad e,v\ge1,\quad(a,v)=1 ,
\end{equation}
for every $C$. Here $\alpha$ is the convolution on the
group and the exponent on $\tau(e)$ may be taken fixed.
This is \cite[(4.1)]{May}.
For $v$ larger than a sufficiently large power of $L$,
Cauchy--Schwarz and the divisor second moment bound the
progression sum by
$O(L^{O(1)}\sqrt{N(N/v+1)})$.
The average over reduced classes obeys the same bound.

For smaller $v$, one of the variables has scale $Z\ge x^{0.03}$
since there are at most twelve. Hold the others fixed at product
$u$. If $(u,ev)>1$ both contributions vanish.
Otherwise the class on the long variable is $a/u\bmod v$.
Its smooth weight can be removed by partial summation,
with a fixed logarithmic loss. For a constant or logarithm
use inclusion-exclusion on $e$ and the elementary count in a
class. For a M\"obius variable use
\[
       \mu(n)\ind_{(n,e)=1}
             =(\mu*\ind_{\{k:k\mid e^\infty\}})(n).
\]
Here $k\mid e^\infty$ means that all prime divisors of $k$
divide $e$. For $k\le\sqrt Z$ use the classical
Siegel--Walfisz estimate for $\mu$ on the resulting intervals
of scale $Z/k$, with any sharp truncation retained.
This estimate follows from the usual zero-free region with
Siegel's theorem, or from the M\"obius case of \eqref{eq:sw}
given after \cite[(4.1)]{May} by dyadic subdivision and
subtraction of initial segments. For $k>\sqrt Z$ use
\[
 \sum_{\substack{k\mid e^\infty\\k>\sqrt Z}}\frac1k
       \le Z^{-1/4}\prod_{p\mid e}(1-p^{-1/2})^{-1}
       \le Z^{-1/4}\tau(e)^2.
\]
The same product handles the harmonic sum over smaller $k$.
Finally summing over the other variables costs at most
$O((N/Z)L^{O(1)})$, proving \eqref{eq:sw}.

\subsect{A convolution below the square root}
Suppose $N M=x$, $x^{0.4}\le N,M\le x^{0.6}$, both sequences
are divisor bounded as above and $\alpha$ satisfies
\eqref{eq:sw}. For $k\ge1$ put
$g_k(n)=(\alpha*\beta)(n)\ind_{(n,k)=1}$. For any fixed
$\eta>0$ we use
\begin{equation}\label{eq:BVconv}
     \sum_{v\le x^{1/2-\eta}}\tau(v)\mathcal E(g_k;v)
                             \ll_{A,\eta} \tau(k)^{C_1} xL^{-A},
\end{equation}
where $C_1$ is fixed independently of $A$.
First omit the weight $\tau(v)$. Expand over the nonprincipal
characters and write
$v=e r$, where $r>1$ is the conductor. Put
$A_e(\chi)=\sum_{(n,ek)=1}\alpha_n\chi(n)$ and define $B_e$
in the same way. An upper bound for the left side is
\[
  \sum_{er\le x^{1/2-\eta},\,r>1}
       \frac1{\varphi(e)\varphi(r)}
       \st_{\chi\bmod r}|A_e(\chi)B_e(\chi)| ,
\]
where the star on characters denotes primitivity.
For $r$ below a sufficiently large fixed power of $L$ sum
\eqref{eq:sw} with auxiliary integer $ek$ against the character
and use the trivial
bound for $B_e$. We have
$\sum_{e\le x}\tau(e)^C/\varphi(e)\ll L^{O_C(1)}$.
For the remaining $r\sim T$, Cauchy--Schwarz and the
multiplicative large sieve \cite[Chapter 7]{IK} give, for
fixed $e$ before the factor $1/\varphi(e)$,
\[
   \ll \frac{L^{O(1)}}{T}\big((T^2+N)N(T^2+M)M\big)^{1/2}
   \ll L^{O(1)}
       \left(T\sqrt x+\frac xT+\sqrt{xN}+\sqrt{xM}\right).
\]
This suffices after summing over $e$ and the dyadic intervals
and choosing the cutoff in $r$ sufficiently large.

Here $\tau(ek)\le\tau(e)\tau(k)$, and the large sieve bounds
are independent of $k$ since the restrictions can be included
in the coefficients before summing over the conductor.

To restore the weight use Cauchy--Schwarz between the unweighted
sum and the corresponding sum with weight $\tau(v)^2$.
The latter is $\ll xL^{O(1)}$ by \cite[Lemma 10.9]{May} with
zero shift, since $|g_k(n)|\ll\tau(n)^{O(1)}$ on an interval
of scale $x$ and $v\le x^{1/2}$. The arbitrary logarithmic
saving in the unweighted sum proves \eqref{eq:BVconv}.

\section{Covering the product ranges}\label{sec:ranges}

Choose one representation \eqref{eq:family} per modulus.
Subdivide $u,d,e$ into dyadic intervals starting at $U,D,E$
and define
\[
  U D E=x^{1/2+\delta},\qquad
          a=\log_x E,\qquad b=\log_x D .
\]
This local use of $a,b$ differs from that in \eqref{eq:family}
by $o(1)$ as $X\to\infty$. In these boxes
\begin{gather}
 -o(1)\le\delta\le0.0085s_0+o(1),\qquad
           s_0-o(1)\le a\le0.06,\qquad b\ge1.06a-o(1),\label{eq:size}\\
 b+a\ge0.1+0.035a-o(1),\qquad
               b+0.6a\le0.1-0.027a+o(1).\label{eq:gaps}
\end{gather}
In fact \eqref{eq:family} implies $1.687a\le0.1$ before the
change of scale. The lower bound for $\delta$ uses the earlier
removal of small moduli.
Grouping two modulus factors requires only a bounded number
of dyadic intervals. All exponent inequalities used below have
fixed margins which absorb the corresponding $o(1)$ changes.
Whenever we group the factors we can sum over the resulting
integers, ignoring how they split. Each modulus in our sum has
been counted just once and the maxima are nonnegative.

\subsect{Products with a factor near the middle}
Suppose some subproduct of the scale parameters has exponent
in $[0.4,0.6]$ in base $x$. Group the variables accordingly,
calling the shorter group $N=x^\nu$, $0.4\le\nu\le0.5$,
and the other $M=x/N$. We need an arbitrary logarithmic saving
in the estimate for the sum of $\mathcal E(\alpha*\beta;l)$
over our moduli, on scale $x$.
For clarity we give the input ranges of \cite{May} in
exponents, with fixed positive margins absorbing its
$\eps$ and logarithmic factors. The coefficients meet
\eqref{eq:sw} and the divisor bounds.

Put $\nu_*=0.5-b+3\delta+0.0002s_0$.
For $0.4\le\nu\le\nu_*$ use \cite[Proposition 5.2]{May}
with $(Q_1,Q_2,Q_3)=(U,E,D)$. Its sufficient inequalities are
\begin{align*}
          a+6\delta&<b<0.1-3\delta-0.6a,\\
  \max(0.5+3\delta-b-a,\ 0.25+6.5\delta+b+a)
          &<\nu<0.5-3\delta-a .
\end{align*}
The upper bound for $b$ and the first lower bound for $\nu$
use \eqref{eq:gaps} and $3\delta\le0.0255a+o(1)$.
The second lower bound is less than $0.38$ since
$a+b\le0.1+0.373a+o(1)$. The upper endpoint $\nu_*$
is allowed since $b-a\ge0.06a-o(1)$.

For $\nu_*\le\nu\le0.5-0.026s_0$ use
\cite[Proposition 5.1]{May} with $R=D$ and $Q$ corresponding
to $ue$. This requires
\[
     6\delta<b<0.1-3\delta,\qquad
             0.5+3\delta-b<\nu<0.5-3\delta .
\]
These inequalities follow from \eqref{eq:size}--\eqref{eq:gaps}.
In particular the margin at the upper end is
at least $0.0005s_0-o(1)$.

\subsect{The balanced products}
For $0.5-0.026s_0\le\nu\le0.5$ forget the factorisation
\eqref{eq:family}. Use only the divisor $v$ in \eqref{eq:small},
choosing it once per modulus. In order to use
Theorem~\ref{th:local} we first remove repeated primes from $v$.

The powerful part of $l$ is $\prod_{p^k\parallel l,\ k\ge2}p^k$.
Among $l\le T$ at most $O(T Z^{-1/2})$ have powerful part
greater than $Z$. Indeed each powerful integer is of the
form $i^2 j^3$, with $j$ squarefree, so there are $O(\sqrt W)$
up to $W$, and we sum reciprocals dyadically from $Z$.
Use $Z=X^{0.001s_0}$ and discard these moduli. The bound
$x^{o(1)}(x/l+1)$ for the discrepancy, summed on dyadic intervals,
makes their cost power saving. For each remaining $l$ let $t$
be the product of those primes of $v$ occurring just once in $l$
and put $q=l/t$. Then
\begin{equation}\label{eq:trim}
 (t,q)=1,\qquad t\ \text{squarefree},\qquad
 0.999s_0-o(1)\le\log_x t\le0.009+o(1).
\end{equation}

For $r\mid t$ let $C_r=\prod_{p\mid r}(I_p-J_p)$ with
$C_1=1$, projecting the given class modulo $l$ to its divisors.
This agrees with \eqref{eq:C} at a product $mn$.
Expanding $\prod_{p\mid t}I_p$ gives the pointwise identity
\begin{equation}\label{eq:peel}
         \Delta_{qt}=J_t\Delta_q+
             \sum_{\substack{rh=t\\r>1}}J_h I_q C_r .
\end{equation}

\subsect{Large conductors in the variable factor}
Take the terms with $qr\ge x^{1/2-0.00002s_0}$.
Write $z=\log_x r$ and $\delta'=\log_x(qr)-1/2$.
Since $\log_x h\le0.00852s_0+o(1)$,
\[
  0.9904s_0\le z\le0.009+o(1),\qquad
    -0.00002s_0\le\delta'\le0.0085s_0+o(1).
\]
Here $q\ge r^{54}$ with room to spare since
$55\cdot0.009<0.5-0.00002s_0$.
The exponents in base $r$ of $N/q$ and $M/q$ are
\[
      1+\frac{\nu-1/2-\delta'}{z},\qquad
      1+\frac{1/2-\nu-\delta'}{z}.
\]
The former is strictly between $0.95$ and $1.0001$ and the
latter strictly between $0.95$ and $1.027$,
using $0.02602/0.9904<0.027$.

For fixed $h,q$, insert the condition $(mn,h)=1$ in the two
coefficient sequences separately. For $r\sim R$ we can use
Theorem~\ref{th:local}, with $r$ the variable label there,
rescaling the coefficients by $x^{o(1)}$.
The modulus and the class are specified when $q,h,r$ are
given. The absolute value and maximum for each label can be
handled by choosing the classes and the phases separately.
Since $q\ll x^{1/2+0.0085s_0+o(1)}/R$, summing over $q$
and over $h$ with weight $1/\varphi(h)$ gives a total
over all dyadic intervals of
\[
           \ll x^{1+o(1)} x^{0.0085s_0}x^{-0.009\cdot0.9904s_0}.
\]
This saves a fixed power.

\subsect{Smaller conductors}
The term $J_t\Delta_q$ in \eqref{eq:peel} has
$q<x^{1/2-0.00002s_0}$ by \eqref{eq:trim}. For the remaining
terms with $qr<x^{1/2-0.00002s_0}$ use, for $r>1$,
\begin{equation}\label{eq:smallC}
              I_q C_r=\sum_{ij=r}\mu(i)J_i\Delta_{qj}.
\end{equation}
The main terms cancel since $J_i J_{qj}=J_{qr}$ and
$\sum_{i\mid r}\mu(i)=0$.
For fixed $h,i$, the weight $J_h J_i$ imposes coprimality
to $hi$ with a factor $1/\varphi(hi)$. Each modulus $w=qj$
arises at most $\tau(w)$ times, with potentially different
classes. Estimate \eqref{eq:BVconv} with $k=hi$ applies.
The sum of $\tau(hi)^{C_1}/\varphi(hi)$ over $h,i\le x$
is bounded by a fixed power of $L$, so the result saves
arbitrary powers of $L$. The same reasoning with $k=t$
treats $J_t\Delta_q$.

\subsect{When no such subproduct exists}
If some individual exponent exceeds $0.6$ it comes from a
smooth variable in \eqref{eq:HB}. For fixed values of all
other variables the discrepancy in a reduced class for this
variable is $O(L^{O(1)})$ by counting and partial summation.
It is zero if their product shares a prime with the modulus.
The cost per modulus is therefore at most $x^{0.4+o(1)}$.
This gives a power saving after summing over $l$.

Otherwise every exponent is below $0.4$. Combine all exponents
at most $0.2$ into a sum $m$. Starting from zero and adding
these one at a time cannot take us across $[0.4,0.6]$, hence
$m<0.4$. The same argument starting at any remaining exponent
$z_i$ gives $m+z_i<0.4$. We have $0.2<z_i<0.4$ and any two
of these have sum exceeding $0.6$. There must be at least
three since $m+\sum_i z_i=1$, and there cannot be four.
Adding the three inequalities $m+z_i<0.4$ gives $m<0.1$.

The three variables are free of the M\"obius cutoffs since
their exponents exceed $0.2$. Use
\cite[Proposition 5.4]{May} with these three smooth weights
satisfying \eqref{eq:gevrey}, the remaining divisor-bounded
weight of scale $x^m$, and modulus factors $u,de$.
An empty complementary product means a weight supported
at one, with dyadic parameter $3/4$ if needed. This changes
the product of the parameters by a bounded factor.
Its sufficient size condition is
\[
  m<\min\left(b+a-4\delta,\
                   \frac{0.5+\delta-b-a}{2}-2\delta\right).
\]
The first term exceeds $0.1$ by at least $0.001a-o(1)$
and the second exceeds $0.18$. This completes the boxes.
Restoring the logarithm and the partitions, the savings with
arbitrarily large powers of $L$ prove \eqref{eq:prime}
for $\Lambda$.

\subsect{Unweighted primes}
For $k=2,3$ the congruence $z^k\equiv a\bmod l$ with
$(a,l)=1$ has at most $(2k)^{1+\omega(l)}=X^{o(1)}$
solutions modulo $l$, by the unit groups at prime powers.
Thus the cost
of squares and cubes up to $X$, including the weights and
both terms of the discrepancy, is
$O((\sqrt X+Y)X^{o(1)})$ after summing over moduli.
For $k\ge4$ even summing over all possible bases and exponents
costs $O(Y X^{1/4}L^2)$.
Partial summation from the weighted primes gives
\eqref{eq:prime} for $\ind_\PP$, retaining both maxima.

\section{How many moduli are covered?}\label{sec:density}

We prove the counting statements in Theorem~\ref{th:primes}.
Work in $(cY,Y]$ for fixed $0\le c<1$, dividing all counts
by $(1-c)Y$. We use only events given by divisibility by
specified primes. The two conditions \eqref{eq:small}
and \eqref{eq:family} can be witnessed by different primes,
which will be important for \eqref{eq:density}.

\subsect{Prime pairs}
First take $s_0=0.001$. Restrict $e,d$ to primes with
exponents $a,b$ satisfying
\[
  0.001\le a\le0.049,\qquad
                   0.1-0.965a\le b\le0.1-0.627a .
\]
Then $b\ge0.052715>1.06\cdot0.049$.
The two primes are distinguished by their disjoint ranges.
Put
\[
  F(a)=\log\frac{0.1-0.627a}{0.1-0.965a},\qquad
              W(u,v)=\int_u^v F(a)\frac{\dd a}a,
\]
and let
\[
  W_L=W(0.001,0.009),\qquad W_H=W(0.009,0.049),
                          \qquad W=W_L+W_H.
\]
Mertens' theorem gives $F(a)+o(1)$ for the sum of $1/d$
at a given $e$, uniformly in the indicated range.
The sum of $1/(ed)$ for pairs with $u\le a\le v$ therefore
tends to $W(u,v)$ by convergence of the harmonic measure
of the prime exponents to $\dd a/a$ on fixed positive
intervals. A single endpoint has limiting measure zero.

For a pair let $\mathcal A_{e,d}$ be the event that $ed\mid l$
and at least one prime in $[X^{0.001},X^{0.009}]$ divides $l$.
Every such $l$ belongs to $\QQ$. If $a\le0.009$ then $e$ itself
suffices. Otherwise the additional primes are all distinct
from $d,e$. Their harmonic sum is $\log 9+o(1)$. Truncating
inclusion-exclusion after eight terms gives a lower bound
for the sum of the densities of all $\mathcal A_{e,d}$ of
\begin{equation}\label{eq:first}
       W_L+W_H\sum_{j=1}^8(-1)^{j-1}\frac{(\log 9)^j}{j!}
                       +o(1)\ \ge\ W_L+0.88W_H+o(1).
\end{equation}
Indeed, sums over $j$ distinct additional primes have the
indicated main terms since the sum of their reciprocal squares
is $o(1)$. The number of rounding errors before normalisation
is $O(X^{0.049+0.1+8\cdot0.009})=o(Y)$.

\subsect{Intersections}
Now use the first two terms of inclusion-exclusion on the
events $\mathcal A_{e,d}$. For their pairwise intersections
drop the additional prime condition. Disjoint pairs cost
at most $W^2/2+o(1)$ in total. When $d$ is shared, the range
of possible exponents $a$ has endpoint ratio at most
$0.965/0.627$. The harmonic sum over $e$ is at most
$\log(0.965/0.627)+o(1)<0.432$. Thus these intersections
cost at most $0.432W/2+o(1)$. For pairs sharing $e$, use
the upper bound
\[
              \frac12\int_{0.001}^{0.049}F(a)^2\frac{\dd a}a+o(1).
\]
Again the rounding errors are negligible since
$2(0.049+0.1)<0.5$.

For clarity the numerical estimates needed here are
\[
  W_L>0.028,\quad W_H>0.178,\quad W<0.207,\qquad
          \int_{0.001}^{0.049}F(a)^2\frac{\dd a}a<0.032 .
\]
For the first three use
\[
 W(u,v)=\sum_{j\ge1}
              \frac{(9.65^j-6.27^j)(v^j-u^j)}{j^2}.
\]
After twenty terms the tail is at most
$(9.65v)^{21}/(21^2(1-9.65v))$.
For the fourth, bound $F(a)$ by $3.38a/(1-9.65a)$
and integrate from zero. With $z=9.65\cdot0.049$ this gives
\[
    \left(\frac{3.38}{9.65}\right)^2
    \left(\frac{z}{1-z}+\log(1-z)\right)<0.032 .
\]
The first twenty terms of the series for $\log(1-z)$ give
a sufficient upper bound. In \eqref{eq:first} one can use
$2.19722<\log 9<2.19723$.
Combining the bounds, the lower limit is at least
\[
  0.028+0.88\cdot0.178
     -\tfrac12\left(0.207^2+0.432\cdot0.207+0.032\right)
           =0.1025035 .
\]

\subsect{Using the same factor twice}
For general $s_0$ restrict to $s_0\le a\le0.009$ and use
$v=e$. Put $W'=W(s_0,0.009)$. The admissible primes $d$ at
fixed $e$ have harmonic sum at most $F(0.009)+o(1)<0.035$.
Also $3.38(0.009-s_0)\le W'<0.031$ by integrating $1/t$
between the two endpoints for $b$.
As before the lower limit of the proportion is at least
\[
       W'\left(1-\frac{0.031+0.035+0.432}{2}\right)
                 \ge 2.53838(0.009-s_0).
\]
This completes the proof of Theorem~\ref{th:primes}.
Taking $u$ prime in $(Y/(2ed),Y/(ed)]$ also gives
$\gg_{s_0}Y/\log Y$ products of three primes by the prime
number theorem and the disjoint ranges of their factors.

The divisor in \eqref{eq:small} is used only for the balanced
products. The factorisation in \eqref{eq:family} is used only
for shorter factors and for the three smooth variables.
The estimate leaves the Elliott--Halberstam conjecture for
all moduli open, including its restriction to prime moduli.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in developing
the arguments, drafting the manuscript, testing finite identities,
checking the references and conducting internal reviews.
These are proposed proofs. No part is claimed to have been
verified and understood by a human. The results in this paper
have not been formally verified in Lean.


\begin{thebibliography}{99}
\raggedright
\interlinepenalty=10000
\setlength{\itemsep}{2.5pt}

\bibitem{BP}
V.~Blomer and A.~Pascadi,
\emph{Bilinear forms with Kloosterman sums via quadratic
characters}. \arp{2607.24311v1}.

\bibitem{Bomb}
E.~Bombieri, \emph{On the large sieve}, Mathematika \textbf{12}
(1965), 201--225. \doi{10.1112/S0025579300005313}.

\bibitem{BFI}
E.~Bombieri, J.~B.~Friedlander and H.~Iwaniec,
\emph{Primes in arithmetic progressions to large moduli},
Acta Math. \textbf{156} (1986), 203--251.
\doi{10.1007/BF02399204}.

\bibitem{BFIerr}
E.~Bombieri, J.~B.~Friedlander and H.~Iwaniec,
\emph{Some corrections to an old paper}. \arp{1903.01371v1}.

\bibitem{CLO}
D.~A.~Cox, J.~Little and D.~O'Shea,
\emph{Ideals, Varieties, and Algorithms},
4th ed., Springer, 2015. \doi{10.1007/978-3-319-16721-3}.

\bibitem{EH}
P.~D.~T.~A.~Elliott and H.~Halberstam,
\emph{A conjecture in prime number theory},
Symposia Mathematica \textbf{4} (1970), 59--72.
\href{https://zbmath.org/0238.10030}{Zbl 0238.10030}.

\bibitem{FKMS}
\'E.~Fouvry, E.~Kowalski, Ph.~Michel and W.~Sawin,
\emph{Bilinear forms with trace functions}.
\arp{2511.09459v4}.

\bibitem{HB}
D.~R.~Heath-Brown, \emph{Prime numbers in short intervals and a
generalized Vaughan identity}, Canad. J. Math.
\textbf{34} (1982), 1365--1377. \doi{10.4153/CJM-1982-095-9}.

\bibitem{IK}
H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory},
Amer. Math. Soc. Colloq. Publ. \textbf{53}, 2004.
\doi{10.1090/coll/053}.

\bibitem{KMS}
E.~Kowalski, Ph.~Michel and W.~Sawin,
\emph{Stratification and averaging for exponential sums:
bilinear forms with generalized Kloosterman sums},
Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{21} (2020),
1453--1530.
\href{https://doi.org/10.2422/2036-2145.201805_002}{\texttt{10.2422/2036-2145.201805\_002}}.
Cited version \arp{1802.09849v5}.

\bibitem{Li}
R.~Li, \emph{Primes in arithmetic progressions to large moduli
and refinements of Harman's sieve}. \arp{2602.20917v6}.

\bibitem{LiMulti}
R.~Li, \emph{Primes in arithmetic progressions to large moduli
with multilinear weights}.
\href{https://hexagonmath.org/2612.01824v1}{Hexagon 2612.01824v1}.

\bibitem{Licht}
J.~D.~Lichtman,
\emph{Primes in arithmetic progressions to large moduli, and
Goldbach beyond the square-root barrier}, with an appendix
jointly written with S.~Drappeau. \arp{2309.08522v1}.

\bibitem{MayI}
J.~Maynard, \emph{Primes in arithmetic progressions to large
moduli I: Fixed residue classes}, Mem. Amer. Math. Soc.
\textbf{306} (2025), no. 1542. \doi{10.1090/memo/1542}.

\bibitem{May}
J.~Maynard, \emph{Primes in arithmetic progressions to large
moduli III: Uniform residue classes}, Mem. Amer. Math. Soc.
\textbf{306} (2025), no. 1544. \doi{10.1090/memo/1544}.
Cited version \arp{2006.08250v1}.

\bibitem{MQW}
D.~Mili\'cevi\'c, X.~Qin and X.~Wu,
\emph{Bilinear forms with Kloosterman sums and moments of
twisted $L$-functions}. \arp{2511.07550v1}.

\bibitem{Myung}
W.~Myung, \emph{Primes in arithmetic progressions to large moduli
beyond $21/40$ (fixed residue) and beyond $1/2$ with uniform
residue classes}, version 1.0.1, 2026.
\doi{10.5281/zenodo.24753126}.

\bibitem{PLevel}
A.~Pascadi, \emph{On the exponents of distribution of primes and
smooth numbers}. \arp{2505.00653v2}.

\bibitem{Pascadi}
A.~Pascadi, \emph{Non-abelian amplification and bilinear forms
with Kloosterman sums}, Geom. Funct. Anal. \textbf{36}
(2026), 1174--1243. \doi{10.1007/s00039-026-00746-0}.

\bibitem{Vino}
A.~I.~Vinogradov, \emph{On the density conjecture for
Dirichlet $L$-series}, Izv. Akad. Nauk SSSR Ser. Mat.
\textbf{29} (1965), 903--934. English translation, Amer.
Math. Soc. Transl. (2) \textbf{82} (1969), 9--46.
\doi{10.1090/trans2/082/02}.

\end{thebibliography}
\end{document}